\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,62,102}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Fixed-Function Quantum and Commuting-Operator Direct Sum Disproof in Multiparty Number-on-Forehead Communication},
  pdfauthor={Shiwei Chen},
  pdfsubject={Interactive communication and the cost of a whole output vector},
  pdfkeywords={number-on-forehead communication, quantum communication complexity, commuting operators, direct sum, strong direct product, lifting}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\E}{\mathbb E}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\priv}{\mathrm{priv}}
\newcommand{\co}{\mathrm{co}}
\newcommand{\Qco}{Q^{\co,p}}
\newcommand{\Qstar}{Q^{*,p}}
\newcommand{\Qun}{Q^p}
\newcommand{\Rp}{R^{p,\priv}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\GIP}{\operatorname{GIP}}
\newcommand{\lift}{\operatorname{lift}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]

\title{\bfseries\LARGE Fixed-Function Quantum and Commuting-Operator\\[2pt]
Direct Sum Disproof in Multiparty\\[2pt]
Number-on-Forehead Communication}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \small \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every fixed $p\ge3$ and every $\alpha>0$ we construct one finite
total Boolean function $F$ for which all sufficiently long blocks $F^N$
can be computed with fewer than $\alpha N$ times the quantum cost of
one copy. A classical private-coin protocol returns the entire vector
with error at most $1/N$ on every input. The single-copy lower bound
allows unrestricted interaction on a prescribed schedule, prior
multipartite entanglement and, more generally, commuting local algebras
with finite quantum wires. This refutes fixed-function direct sum and
strong direct product bounds at the single-copy communication scale.
For the same functions we identify the smaller scale at which a strong
direct product bound holds.

The proof lifts a marked first-difference tree through generalized
inner product. Conditional moments agree on a common cyclic subspace;
retaining its orthogonal complements produces a two-party commuting
protocol. We prove the tree lower bound directly for these laboratories.
A resolvent estimate controls the effect of revealing parts of a local
input, and a bounded dual test transfers this control between prefixes.
An induction on signed amplitudes makes the estimate uniform in tree
depth. A separate Gram factorization bounds what termwise cylinder
tests can prove.
\end{abstract}

\section{Two scales for the same function}\label{sec:intro}

Suppose a single instance of a communication problem costs $q$ qubits.
Must a protocol that returns all $N$ answers spend at least a constant
fraction of $Nq$, once $N$ is large enough for that particular problem?
In number-on-forehead communication the answer is negative even if the
single instance has the benefit of prior entanglement and the block
protocol sends only classical bits. The distinction is between a
constant allowed to depend on the number of players and one allowed to
depend on the entire function.

\subsection{Inputs, laboratories and communication}

In the number-on-forehead (NOF) model of Chandra, Furst and
Lipton~\cite{CFL}, an input is a tuple $(x_1,\ldots,x_p)$ and player $i$
sees $x_{-i}$, the tuple with $x_i$ deleted. In $F^N$ the same player
misses the entire column of $N$ parts of type $i$. Success means that
a designated player returns the \emph{whole} correct vector. The upper
bounds deliver it to everyone. Error is worst-case over input vectors;
cost is a worst-case cap, including on failure. All logarithms are
binary except $\ln$.

A schedule specifies a finite sequence of transfers, their senders
and recipients, and the output player, independently of inputs and
outcomes. There is no round bound. In a transfer the sender acts
locally, then an owned two-dimensional register changes hands. Its
contents may be entangled with other registers; the sender loses access
to the register. We charge one per qubit. We also allow a unit-cost
classical broadcast or a basis broadcast: the isometry
$\ket b\mapsto\ket b^{\otimes s}$ on basis states $b=0,1$, extended
linearly, with one slot for each recipient and optionally one retained
slot. Preparing the extra slots locally and transferring them costs at
most $p-1$. This is coherent fan-out in a specified basis, not cloning
an arbitrary state. Neither timing, routing nor jointly writable quantum
memory supplies a free channel.

We use the following nested quantum models.
\begin{itemize}
\item In $\Qun_\varepsilon$ the players start with local workspaces and
no shared entanglement. In $\Qstar_\varepsilon$ they may start with any
input-independent state on the tensor product of their private spaces.
The spaces have no prescribed dimension.
\item In $\Qco_\varepsilon$ there is a unit vector $\psi$ in a common
Hilbert space $\HH$ and one unital adjoint-closed algebra
$\A_i\subseteq\mathcal B(\HH)$ per player. For distinct players all
elements of the two algebras commute. The vector and algebras are
fixed for \emph{all} views, including pairs of views that cannot occur
together. A local operation is a unitary matrix on the player's own
finite slots with entries in $\A_i$, tensored with the identity on
other players' slots. Clean local slots and retained outcomes are
free. Transfers change slot ownership, not the algebras. The final
decision is local; for a bit we use a self-adjoint unitary sign, and
for a vector a local measurement with the indicated outcomes.
\end{itemize}
Thus $\Qco_\varepsilon\le\Qstar_\varepsilon\le\Qun_\varepsilon$.
All outputs can be stored in basis registers.
Write $\Rp_\varepsilon$ for classical private-coin communication with
the prescribed schedule. Bits can occupy basis slots, with local
randomness generated privately. A variant allowing the next classical
speaker to depend on the public transcript will be specified separately.

\subsection{The separation}

\begin{theorem}[Fixed-function counterexample]\label{th:main}
Fix $p\ge3$. For every power of two $c\ge1024$ set
\[
            m=c^{48},\qquad B=c^8,\qquad T=\ceil{\log(n+1)}.
\]
For all sufficiently large finite $n$ with $T\ge4c$, choose the decoder
of Section~\ref{sec:embedding}. For every sufficiently large finite
gadget length $r$, the finite total Boolean table $F$ of
Section~\ref{sec:table} satisfies
\begin{align}
 \Qstar_{1/3}(F) \ \ge\ \Qco_{1/3}(F)
      &\ \ge\ \frac{cT}{16(p-1)},                                     \label{eq:one}\\
 \limsup_{N\to\infty}\frac{\Rp_{1/N}(F^N)}{N}
      &\ \le\ 280T\log_2 c+p.                                            \label{eq:many}
\end{align}
The upper bound holds also for unassisted qubits. If classical
speakers are selected by previous public bits, it improves to
$140T\log_2 c+p$. For each model
$C\in\{\Rp,\Qun,\Qstar,\Qco\}$, for fixed $0<\varepsilon<1$ and also
for $\varepsilon=1/N$, the same tables satisfy
\begin{equation}\label{eq:scale}
                   C_\varepsilon(F^N)=\Theta_p(NT\log c)
\end{equation}
for all sufficiently large $N$ depending on $F$ and the error. At a
small enough multiple of $NT\log c$, success on a specified law is
exponentially small in $N$.
\end{theorem}

\begin{corollary}[Failure at the single-copy scale]\label{cor:main}
For every $p\ge3$ and $\alpha>0$ there are a power of two $c$
and a single finite total Boolean $F$ such that
\[
  \limsup_{N\to\infty}\frac{\Rp_{1/N}(F^N)}{N\Qco_{1/3}(F)}
   \le \frac{16(p-1)(280\log c+p)}{c}<\alpha .
\]
The numerator may use any of the three quantum models and the
denominator may use either tensor-product benchmark.
\end{corollary}
\begin{proof}
First take a power of two $c$ making the right side strictly less
than $\alpha$. Then fix $n$, the decoder and $r$, in that order.
Equations~\eqref{eq:one} and~\eqref{eq:many} give the claim, using
$T\ge1$. Only $N$ now varies. At any proposed positive fraction of
the one-copy cost, worst-input success can therefore tend to one,
contradicting a uniform strong direct product bound at that fraction.
\end{proof}

\subsection{Where the quantum lower bound enters}

The function has two parts. A tree makes continuing to the next
level expensive in a short interaction but cheap to describe in a
batch. A generalized inner product (GIP) hides one tree input among
$p-1$ foreheads. One player sees all gadget inputs, so that player
can decode the tree input for free. This gives the upper bound
immediately from a two-party batch protocol. For the lower bound,
the same player might use much more than the decoded input.

We address these two issues separately. Sections~\ref{sec:table}
and~\ref{sec:embedding} establish the upper bound and its matching
scale. Section~\ref{sec:lift} gives an interactive lifting theorem:
it keeps the terminal player's entire conditional strategy, but the
two resulting laboratories need only commute. In particular a tensor
lower bound cannot simply be inserted into this reduction.
Sections~\ref{sec:tools}--\ref{sec:induct} prove the necessary commuting
lower bound from first principles. Section~\ref{sec:finite} gives a
terminating specification of the finite table. Section~\ref{sec:limits}
explains why a direct correlation argument sees the amortized scale
but misses the larger single-copy cost.

\paragraph{Relation to the companion constructions.}
The marked first difference and the use of compatible transcripts
come from S.~Chen's randomized two-party construction~\cite{ChenR}.
The classical NOF separation~\cite{ChenN} uses a promise-checking
selector for its exponential gap and also gives an interactive
finite-field lift. Here we use a single binary GIP array, not the
validity selector. The two-party quantum construction~\cite{ChenQ}
supplies the tree architecture, the Ramsey design, the depth
telescoping argument and the block protocol. The additional steps
here are the passage from arbitrary interactive NOF protocols to
commuting laboratories and a proof of tree hardness in precisely
that model. In particular, the reveal estimate below uses bounded
resolvents instead of a density-matrix entropy argument.

\paragraph{Other comparisons.}
Aharoni and Kushilevitz~\cite{AK} studied deterministic NOF savings
by multiplexing. Deterministic and randomized one-way lifting were
studied by Yang and Zhang~\cite{YZlift} and C.~Wang~\cite{CW}.
H.~Wang and Wu~\cite{WW} prove quantum lifting in a one-way
terminal-conservative model where the terminal sees only the gadget
output and the players have no prior entanglement. Quantum advantages
over classical NOF protocols in simultaneous, one-way and interactive
settings~\cite{YZsim,YZone,WWY} compare two costs for a single task.
Our comparison instead puts the stronger resource on the single-copy
side and a classical protocol on the block side.

Information and amortized communication are closely related in
two-party settings~\cite{BR,Tou}. The separation of quantum communication
from classical information~\cite{ATYY} concerns a different benchmark.
The local changes of input used below are related to those in quantum
communication lower bounds such as~\cite{SdW}. Strong product theorems
at scales supplied by generalized discrepancy~\cite{Sher} or quantum
efficiency under product input laws~\cite{JK} motivate keeping the
benchmark explicit: \eqref{eq:scale} and Corollary~\ref{cor:main}
hold for exactly the same tables.

\section{The table and the whole-vector protocol}\label{sec:table}

\subsection{A marked tree and a single gadget}

Write $[a]=\{1,\ldots,a\}$. The two-party table at depth $d$ is
$f_d:\XX_d\times\YY_d\to\{0,1\}$. At depth zero Alice has the answer
bit and Bob has a singleton. At positive depth Alice has an increasing
list $A_1<\cdots<A_m$ in $[n]$, a string $X\in\{0,1\}^n$, a digit
$a\in[B]$ and an array $W\in\XX_{d-1}^{m\times B}$. Bob has a list $D$,
string $Y$, digit $b$ and array $V\in\YY_{d-1}^{m\times B}$. Let $i$
be the first position with $X_i\ne Y_i$. If there is no such position,
or no $j$ with $A_j=D_j=i$, return zero. Otherwise return
\begin{equation}\label{eq:child}
                       f_{d-1}(W_{j,b},V_{j,a}).
\end{equation}
Each side's child is indexed by the \emph{other} side's digit. We call
the list, string and digit the root record. There are no restrictions
across the two input alphabets.

Put $h=p-1$. One forehead carries $z\in\XX_T$, and each of the other
$h$ foreheads carries an $\ell\times r$ binary array $u_i$. Take a
surjection $\pi:\{0,1\}^\ell\to\YY_T$, fixed independently of $r$, and
define
\begin{equation}\label{eq:gadget}
 g(u)_a=\bigoplus_{k=1}^r\prod_{i=1}^h u_{i,a,k},
 \qquad F(z,u_1,\ldots,u_h)=f_T(z,\pi(g(u))).
\end{equation}
Here $\oplus$ denotes addition modulo two. We call the player missing
$z$ Bob. Every other player knows $z$. Finite alphabets can be put on
binary strings by surjections on each forehead, with a fixed section
for restrictions. Unused encodings create no promise.

\subsection{Few transcripts per local input}

For the exact two-party protocol Alice sends successive string bits
and Bob replies with mismatch flags until the first difference or
exhaustion. At a difference, exchange ranks, allowing an absent
symbol. At a continuing root exchange digits and recurse. Return zero
at rejection, and send the leaf bit if a leaf is reached. Thus the
answer is determined by the terminal transcript.

Fix either local input. The position of the first difference determines
all the comparison messages: the two strings agree before this position
and differ there. At a continuing level the common rank determines
that position from the known list. There are at most $mB$ choices,
one for the rank and one for the unknown digit. These choices determine
the next local input as well. At rejection the position or exhaustion
and the other rank or absence give at most $(n+1)(m+1)$ possibilities.
Consequently each local input is compatible with at most
\begin{align}
 M&=2(mB)^T+(n+1)(m+1)\sum_{j=0}^{T-1}(mB)^j
       \ \le\ 4(n+1)(m+1)(mB)^T,                                    \label{eq:M}\\
 \log M&\le 3+T+48\log c+56T\log c\le70T\log c.                       \notag
\end{align}
The full cost of describing an arbitrary position appears at most
once, on rejection.

Pad the finite protocol to $D_0$ fixed directed binary slots with
predictable dummy bits, using the common history to identify the
real bits. For each local input use the uniform distribution over
its compatible terminal transcripts. Condition on each prefix as it
is reconstructed. The next outgoing bit is forced, so multiplying
the conditional probabilities assigned to incoming bits gives the
reciprocal of the number of compatible transcripts. In particular,
on any run the two players' total negative log prediction probability
is at most $2\log M$.

\subsection{Batching with an absolute cap}\label{sec:batch}

At a slot of $N$ parallel ideal runs the sender has a word $w$ of
$N$ bits. The receiver has the product law $P$ of its $N$ current
predictions. Put
\[
 s=\ceil{\sqrt N},\qquad u_*=\ceil{\log(12D_0(N+1)^3)}.
\]
At this slot give each possible word an independent public random
binary string of length $N+u_*$, fresh across slots. Test thresholds
$0,s,2s,\ldots$ strictly below $N$, then $N$. At threshold $u$ the
sender extends the transmitted prefix of the string for $w$ to length
$u+u_*$. The receiver checks all words of probability at least $2^{-u}$,
or all words at the last test, and sends a flag to stop at the first
match. Resolve ties in fixed order.

There are at most $2^u$ candidates at a test. On the ideal histories
the probability of a wrong candidate matching is at most $2^{-u_*}$
by a union bound. Include \emph{all} these tests, even those not
reached. There are at most $D_0(N+1)$ of them. Until the first wrong
decision the histories are ideal, so the probability of any such
collision is at most $1/(12(N+1)^2)$.

On collision-free runs a slot uses at most
$-\log P(w)+s+u_*$ hash bits and at most $\ceil{N/s}+1$ flags. Indeed
the first threshold at least $-\log P(w)$ includes $w$, and the final
test includes it even if $-\log P(w)>N$. Impose the cap
\begin{equation}\label{eq:cap}
     \ceil{2N\log M}+D_0\bigl(s+u_*+\ceil{N/s}+1\bigr).
\end{equation}
The transcript product identity proves that no collision-free run
overflows. Use defaults on impossible histories and stop with defaults
on overflow. The public flags and the threshold schedule determine
all speaking turns and lengths, including on erroneous paths.

\paragraph{Private coins.}
Independently sample $J=2^{\ceil{\log(N^3)}}$ full public tapes.
For any fixed input vector the probability that at least
$k=\ceil{J/N}$ tapes fail is bounded by
\[
  \binom{J}{k}\bigl(12(N+1)^2\bigr)^{-k}
       \le \left(\frac{3N}{12(N+1)^2}\right)^k .
\]
Here $k!\ge(k/e)^k$ by integrating $\ln t$, and $e\le3$.
Since $k\ge N^2$, a union bound over $(|\XX_T||\YY_T|)^N$ input
vectors succeeds for sufficiently large $N$ with the table fixed.
Fix such a tape list. A player sends a private uniform index in
$O(\log N)$ bits. Fewer than $k$ bad tapes give error at most $1/N$
on each vector. For smaller $N$ use the exact protocol.

In~\eqref{eq:gadget} Bob computes $\pi(g(u))$ locally, and one other
player plays Alice. On success both recover the answers. Posting
them to everyone adds at most $pN$ bits even by individual transfers.
For a prescribed schedule, replace each bit of the capped two-party
stream by two directed slots with one dummy, padding to the full cap
before posting. This works also with computational-basis qubits and
no entanglement. At fixed $F$, the second term of~\eqref{eq:cap} is
$o(N)$. Equations~\eqref{eq:M} and~\eqref{eq:cap} give
\eqref{eq:many}, including the improved constant without the doubling.
In particular $1/N$ is a specific choice of the whole-vector
$o(1)$ error.

\section{GIP tests and the matching product bound}\label{sec:embedding}

The operator estimate that controls the vector task will also be
used on words in a protocol's local operations. It is useful to
state it before taking any circuit expansion. For $h\ge2$ let
\[
             \rho_h=(1-2^{1-h})^{1/2^{h-1}}<1 .
\]

\begin{lemma}[Operator cylinder estimate]\label{lem:cylinder}
Let $u_1,\ldots,u_h$ be independent uniform binary arrays as
in~\eqref{eq:gadget}. Suppose $M_i(u_{-i})$ are contractions and
the algebras of different players commute across all views. For a
nonempty set of rows $J$ put $\chi_J(v)=(-1)^{\sum_{a\in J}v_a}$.
Then
\begin{equation}\label{eq:cylinder}
   \norm{\E_u\,\chi_J(g(u))\prod_{i=1}^h M_i(u_{-i})}
       \le \rho_h^{r|J|}.
\end{equation}
\end{lemma}

\begin{proof}
This is an operator version of the GIP Cauchy--Schwarz argument
of~\cite{BNS}; compare also~\cite{BBBL}. Place $M_1$ on the left
and first average over $u_1$ in the remaining expression $K$. Then
\[
   (\E M_1K)^*(\E M_1K)\le \E K^*M_1^*M_1K\le\E K^*K,
\]
where the outer means are over the other inputs. Expand $K^*K$
with two independent copies of $u_1$. Group by player, keeping
the order $W_i(u_1^0)^*W_i(u_1^1)$ of the remaining local factors.
Each is still a contraction missing $u_i$. Repeat until the first
$h-1$ inputs have been doubled. The $2^{h-1}$-st power of the
original norm is at most the norm of the resulting mean. The last
operator is independent of $u_h$. In each active entry the coefficient
of $u_{h,a,k}$ in the remaining binary phase is
$\prod_{i<h}(u^0_{i,a,k}\oplus u^1_{i,a,k})$ by distributivity.
Averaging over $u_h$ gives zero unless every such coefficient is zero.
The $r|J|$ events are independent, each of probability $1-2^{1-h}$.
Taking roots proves the assertion.
\end{proof}

For $M=\prod_i M_i$, Fourier expansion of a singleton gives
$\|\E[\ind_{g=v}M]-2^{-\ell}\E M\|\le\rho_h^r$. The same holds
for identities. If $\rho_h^r<2^{-\ell}$, every fiber is nonempty and
\begin{equation}\label{eq:fiber}
    \norm{\E[M\mid g=v]-\E M}
       \le\frac{2\rho_h^r}{2^{-\ell}-\rho_h^r}.
\end{equation}
A sum of a bounded number of such products costs only that multiplier.

\subsection{A restriction using all foreheads}

Set $L=T\log B=8T\log c$. Force a continuing root at every level:
use fixed lists with first marker one, opposite first string bits
and Alice digit one. For a word $v$ of $T$ base-$B$ digits let Bob
use its digit for each level at all vertices of that level. Regard
$v$ as $L$ bits by encoding digits $1,\ldots,B$ as $0,\ldots,B-1$.
For any $z'\in\{0,1\}^L$, Alice can place $z'\cdot v\bmod 2$ at
the leaf indexed by each such word. Distinct words reach distinct
Alice leaves.

Choose $\ell\ge L+1$ with $2^{\ell-1}\ge|\YY_T|$. Reserve codes
$(v,0,\ldots,0)$ for the indicated Bob trees, and use the other
codes to cover $\YY_T$. On each gadget forehead store an $L$-bit
string in the first column of the first $L$ rows, zero elsewhere.
The resulting restriction is
\[
             \GIP_{p,L}(w_1,\ldots,w_p)
                  =\bigoplus_{a=1}^L\prod_{i=1}^p w_{i,a}.
\]
Each forehead map uses just its own source input. Thus the
restriction respects NOF views for every $r\ge1$.

\begin{proposition}[Product bound at the amortized scale]\label{prop:product}
On $N$ independent uniform instances of this restriction, a protocol
with $t$ individual qubit transfers satisfies
\begin{equation}\label{eq:product}
  \Pr[\text{all correct}]
        \le (2^{1/4}3/4)^N+4^t\rho_p^{LN/4}.
\end{equation}
\end{proposition}
\begin{proof}
Expand each passing qubit in its basis, inserting a bra at the sender
and a ket at the recipient. The state is a sum of $2^t$ products of
local contractions on the prior vector. A local output sign, including
any parity of the reported bits, has expected value given by at most
$4^t$ matrix elements after expanding also the adjoint. In each term
one can group operators by player since distinct players' entries
commute. Local slots can be contracted with their initial vectors.
Thus correlation with a GIP sign on $b$ independent columns is at
most $4^t\rho_p^b$ by Lemma~\ref{lem:cylinder}. Fixing the coins
gives the same conclusion for classical protocols.

Expand the all-correct indicator as the product of the $N$ signed
agreement factors $(1+(-1)^{F_i+\widehat F_i})/2$, where
$\widehat F_i$ denotes the reported bit. For a subset of $j$ factors,
freeze the other instances. The desired parity is GIP on $Lj$ columns.
Bound light subsets by one and the others by the preceding estimate.
This gives
\[
   2^{-N}\sum_{j<N/4}\binom{N}{j}+4^t\rho_p^{LN/4}.
\]
For $J\sim\operatorname{Bin}(N,1/2)$, $\E 2^{-J}=(3/4)^N$,
giving~\eqref{eq:product}.
\end{proof}

For $t\le LN\log(1/\rho_p)/16$ the second term is at most
$\rho_p^{LN/8}$, and $2(3/4)^4<1$. A charged broadcast expands
to at most $p-1$ transfers. Thus success tends to zero exponentially
at a sufficiently small multiple, depending only on $p$, of $NT\log c$.
Worst-input success is at most the displayed average. Together
with~\eqref{eq:many} this proves~\eqref{eq:scale}.

\section{Interactive lifting into commuting laboratories}\label{sec:lift}

A fiber of $g$ may change every operation performed by Bob. We will
match the joint moments on the \emph{other} side, including moments
mixing alternative outer inputs. The matching identifies a common
part of several Hilbert spaces. Bob will be allowed to leave that
part in the course of the protocol.

\paragraph{From channels to wire circuits.}
For ordinary quantum protocols keep the environments of local operations: the column of
operation elements $K_j$ is isometric since $\sum_j K_j^*K_j=I$.
A local isometry extends on extra slots to a unitary by the dilation
in Lemma~\ref{lem:match}. Equivalently one can keep arbitrary private
environment spaces in the tensor factors, using spare copies of the
input and output spaces for the extension. A mixed prior state can
be purified with the extra factor assigned to one player. These
conventions include measurements and local classical control. The
proof uses only finitely many views and operations in any one circuit.

\begin{theorem}[Interactive GIP lift]\label{th:lift}
Let $f$ be a finite two-party Boolean table, possibly with a promise,
and fix $\ell$ and a surjection $\pi$ onto its second alphabet.
Use~\eqref{eq:gadget} with $f$ in place of $f_T$ and the induced
promise. If for unbounded $r$ there are all-views commuting NOF
protocols with at most $q$ individual transfers and error at most
$\varepsilon$, then $f$ has a two-party commuting protocol with at
most $q$ transfers and error at most $\varepsilon$. Correctness on
a promise is required only on legal pairs; operations are defined
at every local input.
\end{theorem}

\begin{proof}
By passing to a subsequence fix the schedule and output player.
There are only finitely many possibilities after combining free
local operations between transfers. Group the $h$ players seeing $z$
into Alice. Absorb their internal transfers into her operations;
Bob retains the entire gadget as his view.

Reserve one clean qubit per external crossing, initially owned by
its sender. The sender can swap the outgoing state into it and the
receiver can store it by a swap into a clean private slot. The crossing
itself only reassigns the slot. In the bases of currently owned wire
slots each local operation is a square unitary matrix with operator
entries on the private workspaces. Include also the final local sign.
All entries and their adjoints have norm at most one. Private slots
can be kept throughout, so even the intermediate entries act on fixed
spaces.

For each $z$ take symbols for all of Alice's matrix and sign entries.
Their realizations still depend on $u$. Each entry is a sum of a
bounded number of products of contractions belonging to the $h$
respective players and missing their respective inputs. Indeed, fixing
wire indices gives local compressions. For an internal transfer exchange
a sender slot and a clean recipient slot by the swap
\[
              \sum_{a,b=0}^1 |a\rangle\langle b|
                              \otimes |b\rangle\langle a|.
\]
This expansion is an operator identity even off the used state space.
A fixed word in entries and adjoints, allowing $z$ to change at each
letter, retains the asserted form by distributivity and regrouping.
Its number of terms depends only on the word and schedule, not on $r$
or the dimensions. The argument uses only cross-player commutation
and separate finite slots.

\paragraph{Conditional moments.}
Add symbols for Bob's entries, evaluated on the actual $u$. For each
$v\in\{0,1\}^\ell$ and each word $w$ in this finite alphabet and its
adjoints form
\[
           \E\bigl[\ip{\psi}{w\psi}\mid g(u)=v\bigr].
\]
The vector here includes all initial private data and is independent
of $u$. The conditional means exist for all sufficiently large $r$.
Pass to one subsequence on which the countably many bounded moments
converge, and denote the limits by $\varphi_v(w)$. By~\eqref{eq:fiber}
all Alice-only words have the same limits for every $v$. In particular
the Gram matrices of words in different Alice settings agree jointly.
We make no such assertion for Bob's words.

\paragraph{Word spaces and gluing.}
For each $v$ form the Gelfand--Naimark--Segal (GNS) space $\HH_v$:
give formal words the inner product $\varphi_v(w^*w')$, quotient by
null vectors and complete. Positivity holds before taking limits.
For any polynomial $a$ and letter $S$ the inequality
$\varphi_v(a^*S^*Sa)\le\varphi_v(a^*a)$ makes left multiplication a
well-defined contraction, with adjoint the adjoint letter.
Unitarity, the sign identities and all cross-laboratory commutations
hold on the dense word span, since the corresponding identities
inside arbitrary word contexts hold before taking limits. The empty
word is a unit vector.

The closed span $\mathcal K$ of Alice words is canonically the same
in every $\HH_v$, including the action of every Alice letter. It
reduces those letters because adjoints are included. Write
$\HH_v=\mathcal K\oplus E_v$ and use the single space
\[
                        \mathcal K\ \oplus\ \bigoplus_v E_v .
\]
Alice acts by the common action and her original actions on all
the complements. For input $v$, Bob uses his entire original action
on $\mathcal K\oplus E_v$ and a trivial legal circuit on each other
$E_w$: identity wire matrices and constant sign. On the first
summand a Bob entry may have off-diagonal blocks $b_{01},b_{10}$
between $\mathcal K$ and $E_v$. For any Alice entry the equations
\[
        A_{\mathcal K}b_{01}=b_{01}A_v,\qquad
              A_vb_{10}=b_{10}A_{\mathcal K}
\]
still hold by the original commutation. On the other summands the
new entries are scalar. Thus every Bob choice commutes with every
Alice choice. Compressing Bob to $\mathcal K$ alone could destroy
unitarity.

Use the common empty word as prior vector. Given his outer input,
Bob chooses a fixed encoding $v$ under $\pi$. The joint circuit
stays in $\mathcal K\oplus E_v$. Its expected output sign is a finite
linear combination of the corresponding moments, obtained by expanding
the wires in the circuit and its adjoint. On each legal pair the
required accuracy survives conditioning and passage to the limit.
This gives the claimed protocol on a separable space.
\end{proof}

\section{Three estimates for commuting laboratories}\label{sec:tools}

For the rest of the single-copy proof we use two commuting algebras
$\A,\B$ on a separable Hilbert space. We can enlarge them to mutual
commutants: take the commutant of Alice's original algebra for Bob,
then its commutant for Alice. Reversing inclusions shows that the
triple commutant is the first. With finite slots added on both sides,
each laboratory consists of matrices over its algebra acting trivially
on the other slots. Checking matrix units shows that they remain
mutual commutants. We use the same letters for these enlargements.
When a local map is rectangular, one can apply the other side's map
before or after it, identifying unchanged slots in the natural way.

Inner products are linear on the right. Put
$\omega_\xi(S)=\ip{\xi}{S\xi}$. The norm of a Hermitian functional
is the supremum of its absolute value on self-adjoint contractions:
rotate a general contraction by a phase and take the Hermitian part.
The estimates below hold uniformly over the laboratories, including
after a transfer.

\subsection{Products and a local change of vector}

After $t$ transfers, starting from a shared vector with input-dependent
local isometries, the state can be written as
\begin{equation}\label{eq:productform}
                   L_t A(x)C(y)\psi,\qquad L_t=2^{2t},
\end{equation}
where $\psi$ is a fixed unit vector, possibly enlarged, and $A,C$
are rectangular local contractions. Indeed expand the $t$ crossings
to get $s=2^t$ product terms. Give the two sides equal coherent
labels with amplitudes $s^{-1/2}$ on the diagonal pairs. Form each
local block row from the $s$ corresponding maps divided by $\sqrt s$.
The row times its adjoint is at most $I$. The resulting vector is
the sum divided by $s^{3/2}$; shrink one row further to get the common
prefactor $s^2$.

More generally, two products on unit vectors with nonnegative
prefactors $L_i$ can be added or subtracted with prefactor
\begin{equation}\label{eq:sumrule}
                  (L_1^{2/3}+L_2^{2/3})^{3/2}\le 2(L_1+L_2).
\end{equation}
Use $L_i^{1/3}/(\sum_j L_j^{2/3})^{1/2}$ for the amplitude of
the $i$th shared vector in its diagonal label sector and for its
weight in each row. Put the sign in one row. A zero sum of prefactors
needs no labels. We also use coherent local sampling: stack maps in
orthogonal labels with coefficients $\sqrt{p(x)}$. The column's
Gram operator is the probability average of the individual Grams.

\begin{lemma}[Domination on the other laboratory]\label{lem:dom}
If a Hermitian functional $\lambda$ on $\B$ satisfies
$-d\omega_\xi\le\lambda\le d\omega_\xi$, there exists a self-adjoint
$H\in\A$ with $\|H\|\le d$ such that
$\lambda(S)=\ip{\xi}{HS\xi}$. For positive $\lambda$ one may take
$H\ge0$.
\end{lemma}
\begin{proof}
On $\B\xi$ use the form $(R\xi,S\xi)\mapsto\lambda(R^*S)$.
The two positive bounding forms vanish on null vectors by
Cauchy--Schwarz, so this is well defined. Its absolute diagonal
is bounded by $d$ times squared norm. Polarization and representation
of bounded Hermitian forms give a self-adjoint operator with the
stated bounds on the cyclic closure. Moving a factor across the form
shows commutation with $\B$. Extend by zero on the orthogonal
complement, which is reducing, and use $\B'=\A$.
\end{proof}

\begin{lemma}[Local matching]\label{lem:match}
For arbitrary vectors $\xi,\eta$, after adding a clean Alice slot
there is an Alice unitary $U$ with
\begin{equation}\label{eq:match}
         \|\xi-U\eta\|^2\le
           3\norm{(\omega_\xi-\omega_\eta)|_{\B}} .
\end{equation}
\end{lemma}

This Uhlmann-type estimate~\cite{Uhl} needs neither a Schmidt
decomposition nor normalized vectors. For related treatments of
fidelity and purification on operator algebras see~\cite{BFS,LSW}.

\begin{proof}
Maximize $\Re\ip{\xi}{a\eta}$ over contractions $a\in\A$.
A maximizing sequence has a subsequence converging in matrix
elements on a countable dense set. The limiting contraction commutes
with $\B$, so it belongs to $\A$. Dilate it on two Alice slots to
\[
                U=\begin{pmatrix}
                  a & (I-aa^*)^{1/2}\\
                  (I-a^*a)^{1/2} & -a^*
                \end{pmatrix}.
\]
The square roots and intertwining identity follow by polynomial
approximation, for instance by the absolutely convergent binomial
series for $\sqrt{1-t}$ on $[0,1]$. The formula also works with
different input and output spaces, interchanging the spare spaces.
Identify both original vectors with their clean-slot embeddings.

Put $\eta'=U\eta$. On the enlarged Alice algebra the functional
$\varphi(a')=\ip{\xi}{a'\eta'}$ has $\varphi(I)=\|\varphi\|$:
compress $a'U$ to its first block and allow a phase. Thus $\varphi$
is positive. Indeed testing $\exp(itD)$ at zero for self-adjoint $D$
shows that $\varphi(D)$ is real; then testing $I-D$ for $0\le D\le I$
gives nonnegativity.

Let $\zeta=\xi+\eta'$ and $\theta=\xi-\eta'$. The map
$a'\zeta\mapsto a'\theta$ is contractive since the difference of
squared norms is $4\varphi((a')^*a')\ge0$. It is symmetric on this
domain by Hermiticity of $\varphi$. Extend continuously and by zero
off the closed domain $\mathcal M$. The resulting operator $L_0$
commutes with Alice since the domain reduces Alice and the map
intertwines her actions. With $P$ the domain projection,
$PL_0=L_0^*P$. Hence
\[
                S=L_0+L_0^*-PL_0\in\B,\qquad S=S^*,\quad
                \|S\|\le3,\quad S\zeta=\theta .
\]
It follows that
$\omega_\xi(S)-\omega_{\eta'}(S)=\Re\ip{\theta}{S\zeta}=\|\theta\|^2$.
Alice's unitary and her extra slot do not change the restriction to
Bob. This proves~\eqref{eq:match}.
\end{proof}

\subsection{A resolvent budget for sequential reveals}

Fix a protocol time $t\le c$. Keep an independent Bob input coherent
in local labels and let Alice's input $x$ be classical. Write
$\sigma_x$ for the resulting state functional on Bob. Reveal Alice's
input in any finite succession of refinements. At reveal $i$ let
$\Delta_i$ be the norm of the change between the old and new
conditional means of $\sigma_x$.

\begin{lemma}[Reveal budget]\label{lem:budget}
For any list of at most $m=c^{48}$ selected steps, possibly with
uncounted refinements between them,
\begin{equation}\label{eq:budget}
             \left(\sum_i(\E\Delta_i)^2\right)^{1/2}\le400c .
\end{equation}
The same bound holds with the laboratories interchanged.
\end{lemma}

\begin{proof}
Apply only Bob's coherent column in~\eqref{eq:productform} to
$\psi$ and normalize the resulting nonzero vector to $\xi$.
Against every positive Bob test we can drop $A^*A\le I$. Thus
$\sigma_x\le D\omega_\xi$ simultaneously for all $x$, with
$D=2^{4c}$. Unchanged Alice slots can be padded. By
Lemma~\ref{lem:dom} choose representatives $0\le h_x^0\le DI$
in Alice's laboratory. Smooth to $h_x=(I+h_x^0)/2$, so
$I/2\le h_x\le DI$ and $\ip{\xi}{h_x\xi}=1$. Take conditional
means of these \emph{same} representatives.

For one step let $h$ be the old mean, $k=h+H$ the new one and
$\mathcal P$ the past. Then $\E[H\mid\mathcal P]=0$. For
$T\in\A$ write $\lambda_T(S)=\ip{\xi}{TS\xi}$ on $\B$.
We have $\Delta_i=2\|\lambda_H\|$. For $s>0$ set
$R=s(s+h)^{-1}$, $R'=s(s+k)^{-1}$, writing $s$ for $sI$.
The inverse difference identity applied twice, in order, gives
\begin{equation}\label{eq:res}
             s(R'-R)=-RHR+RH(s+k)^{-1}HR .
\end{equation}
Conditioning removes the linear term. At each fixed $s$ this yields
\begin{equation}\label{eq:gain}
       \sum_i\E\|(s+k)^{-1/2}HR\xi\|^2\le1.
\end{equation}
Indeed all expected gains are nonnegative and the full sum telescopes:
$R_{\rm last}\le I$ and $s(I-R_{\rm first})\le h_{\rm first}$.
The initial expectation against $\xi$ is one. This proves the
inequality also for a sublist. All inverses used here are bounded
and commute with the opposite laboratory.

Differentiate $RHR$ in $\ln s$. Its derivative is $JHR+RHJ$,
where $J=R-R^2$. The associated functional norm is at most
\[
             2\|(s+k)^{-1/2}HR\xi\|\,\|(s+k)^{1/2}J\xi\|.
\]
For the first term move a Bob contraction past the Alice operators
and apply Cauchy--Schwarz; for the second use its adjoint. The
conditional mean square of the second factor is
$\ip{\xi}{J(s+h)J\xi}\le1$, since
$J(s+h)J=s^2h^2(s+h)^{-3}\le h$. Consequently the \emph{means}
of the derivative norms have Euclidean norm at most two across
steps, by Cauchy--Schwarz in probability and~\eqref{eq:gain}.
This is where taking the mean before squaring matters.

Integrate in $\ln s$ from $s_-=2^{-20c}$ to $s_+=2^{20c}$.
At the lower endpoint $\|RHR\|\le4Ds_-^2$; at the upper one
$\|H-RHR\|\le2D^2/s_+$ since $\|I-R\|\le D/s_+$.
The triangle inequality in Euclidean norm, undoing the smoothing,
bounds the left side of~\eqref{eq:budget} by
\[
  4\ln(s_+/s_-)+2\sqrt m\,(4Ds_-^2+2D^2/s_+)\le400c.
\]
Here $48\log c\le c$ at $c=1024$ and persists on doubling.
No relative entropy enters the estimate.
\end{proof}

\subsection{Duality and bounded tests}\label{sec:dual}

Fix a unit vector $\psi$, a self-adjoint Alice contraction $P$ and
a Bob contraction $C$ that may change Bob's slots. Put $R=C^*C$.
On the intermediate space with Alice's input slots and Bob's output
slots, Bob's tests are the same as on the final space: their entries
act trivially on either set of Alice slots.

\begin{lemma}[A capped dual test]\label{lem:dual}
For self-adjoint Bob tests on his output slots,
\begin{equation}\label{eq:dual}
 \Phi(P,R):=
   \sup_{\substack{S=S^*\in\B\\\|S\|\le1}}
          |\ip{C\psi}{PS C\psi}|
      =\inf_{\substack{X=X^*\in\A\\ X\ge P,\ X\ge-P}}
          \ip{\psi}{XR\psi}.
\end{equation}
For $H_0\ge2$ put $H_1=H_0+1$. There is a choice $X(P,R)$
minimizing the right side under $\|X\|\le H_1$, with cost at
most $\Phi(P,R)+2/H_0$. If $\widehat R$ averages $r_0$
independent positive contractions of mean $R$, then for fixed $P$
\begin{equation}\label{eq:empirical}
 \E\ip{\psi}{X(P,\widehat R)R\psi}
           \le \Phi(P,R)+2/H_0+2H_1/\sqrt{r_0}.
\end{equation}
\end{lemma}
\begin{proof}
Split $S$ as $(I+S)/2-(I-S)/2$. Positivity and commutation bound
the absolute pairing by each feasible cost. Conversely the infimum
as a function $p_0$ of a self-adjoint argument is a finite seminorm
by addition and scaling of majorants. On positive arguments it equals
$\omega_{C\psi}$. Extend the real linear functional on the line
through $P$ attaining $p_0(P)$ to one dominated by $p_0$. Explicitly,
given an extension $\lambda$ on a subspace, choose its value at a new
argument $u$ between
\[
   \sup_v\{\lambda(v)-p_0(v-u)\}\quad\text{and}\quad
   \inf_v\{p_0(v+u)-\lambda(v)\}
\]
over the old subspace. Subadditivity orders the endpoints, and a
maximal extension has full domain. Its complexification lies between
$\pm\omega_{C\psi}$ in functional order. Lemma~\ref{lem:dom} with
the sides reversed represents it by a self-adjoint Bob contraction
on the intermediate space. This proves equality.

Every feasible $X$ is positive. Replace it by
\[
                  X(I+X/H_0)^{-1}+I/(H_0-1).
\]
The first term is at most $X$ and at most $H_0 I$. Its quadratic
form at $v$ is $\inf_w(\ip{w}{Xw}+H_0\|v-w\|^2)$ by completing
the square. For $D=\pm P$ and $d=v-w$,
\[
 \ip{v}{Dv}=\ip{w}{Dw}+2\Re\ip{d}{Dv}-\ip{d}{Dd}
    \le\ip{w}{Xw}+H_0\|d\|^2+\|v\|^2/(H_0-1).
\]
Taking the infimum shows feasibility of the replacement. The added
cost is at most $1/(H_0-1)\le2/H_0$. A capped minimizer exists by
the bounded matrix-element argument of Lemma~\ref{lem:match}. Fix
one choice for each pair of arguments, laboratory and reference
vector, independently of any unlisted data.

Finally $\E\|(\widehat R-R)\psi\|^2\le1/r_0$ by expansion, since
independent centered cross terms vanish. Change the objective to
$\widehat R$ and back, using capped optimality at $\widehat R$.
The two changes together cost at most $2H_1\|(\widehat R-R)\psi\|$
even for the fitted test. This proves~\eqref{eq:empirical}, also
conditionally when the samples are drawn after fixing $P$.
\end{proof}

\section{A common design for short protocols}\label{sec:design}

The difficulty at a root is that Bob must share exactly the prefix
at which Alice's selected data are revealed. The budget of
Lemma~\ref{lem:budget} applies to successive reveals with \emph{one}
Bob ensemble. To move its conditioning point we use a test that does
not name the earlier marker pools. This leaves gaps in which a Ramsey
argument can control its variation.

Fix any two child marginals. A block consists of at most $c$
individual transfers from a unit shared start with arbitrary local
input-dependent isometries. Pad by inert transfers to $c$ when needed.
An initial preparation is followed at each step by sender processing
and a transfer; other local processing can be deferred to the next
use or absorbed into the continuation.

\paragraph{Design and independent experiment.}
A design consists of an initial point $u_0$ and then $m$ disjoint
ordered groups of times in $[n]$. In group $j$ there is a cutoff
$q_j$, a pool of $K$ possible marker times, and an endpoint $e_j$,
strictly in this order. Allow spare points between named times.
Choose a uniform rank $j$, independent uniform digits $a,b$ and a
uniform common prefix of the strings through $q_j$. At fixed design
and these parameters, generate the two inputs independently. Each
side samples one uniform marker per group, independent fair tail
bits and independent children from its marginal. Retain the full
inputs coherently in orthogonal labels and control the circuit by
them. The selected local variables are
\begin{equation}\label{eq:selected}
 U=(A_j,X_{q_j+1:e_j},W_{j,b}),\qquad
 V'=(D_j,Y_{q_j+1:e_j},V_{j,a}).
\end{equation}
At time $t$ let $\Delta^A_t$ be the mean over $U$ of the norm
change on Bob's laboratory upon conditioning on $U$, leaving
Bob's input coherent. Define $\Delta^B_t$ symmetrically; time zero
is after preparation.

\begin{lemma}[Short-block design]\label{lem:design}
For sufficiently large finite $n$ depending only on $c$, there is
a probability law on designs such that every block satisfies
\begin{equation}\label{eq:design}
            \E\sum_{t=0}^c(\Delta^A_t+\Delta^B_t)\le c^{-17}.
\end{equation}
The law may depend on the child marginals, but the threshold for
$n$ is independent of them and of all laboratory dimensions.
\end{lemma}

\begin{proof}
We start with one common prefix for all ranks. Fix the time, design and digits. Use $A(x),C(y)$ for the maps
of~\eqref{eq:productform}, where the argument distinguishes the
map $A(x)$ from the marker list. Put $\Lambda=2^{2c}$, so
$L_t\le\Lambda$. Refine Alice's conditioning by also revealing her
earlier markers. At fixed rank and prefix these are independent
of $U$, so the refined mean norm upper bounds the original one by
convexity. With a uniform full string $Z$ set
\begin{align*}
 R_A&=(A_{<j}, X_{\le q_j}=Z_{\le q_j}),\\
 P&=\E[A(x)^*A(x)\mid R_A,U]-\E[A(x)^*A(x)\mid R_A],\\
 R_u&=\E[C(y)^*C(y)\mid Y_{\le u}=Z_{\le u}].
\end{align*}
These are one-side means at the fixed design and digits; $P$ is
a self-adjoint contraction. Restriction to Bob eliminates cross
terms between Alice's labels. The refined change is therefore
$L_t^2\Phi(P,R_{q_j})$ by~\eqref{eq:dual}, before averaging over
the revealed values.

First use $R_{u_0}$ for every rank, with Bob's coherent ensemble
conditioned only through $u_0$. For each successive rank reveal
Alice's bits through $q_j$, then her group in~\eqref{eq:selected}.
The previously revealed segments and intervening bits give exactly
the required prefix. Earlier selected children have also been
revealed; forgetting them can only decrease the mean norm change
by convexity, since the new group is independent of them. Apply
Lemma~\ref{lem:budget} to the $m$ group steps, using the common
initial prefix. Cauchy--Schwarz for the uniform rank gives
\begin{equation}\label{eq:initial}
             \E L_t^2\Phi(P,R_{u_0})\le400c/\sqrt m.
\end{equation}

\paragraph{The two prefix tests.}
Choose integers $H_0,r_0,K$ successively large, then $\kappa>0$
small, with $H_1=H_0+1$, so that
\begin{equation}\label{eq:slack}
 \Lambda^2\left(\frac2{H_0}+\frac{2H_1}{\sqrt{r_0}}
      +\frac{2H_1m(r_0+1)}{K}+H_1(2m+2)\kappa\right)\le c^{-20}.
\end{equation}
Consider an arbitrary finite mixture of blocks with index $\omega$.
All operations and reference vectors for a given block are fixed
before the design. Average $r_0$ auxiliary independent Bob marker
lists to form $\widehat R_{u_0}$: for each list use the exact mean
of $C^*C$ over all other Bob data conditional on the prefix through
$u_0$. Draw an independent actual Bob list $D$. Fix the lists and
the earlier Alice markers. Define positive contractions
\begin{equation}\label{eq:tests}
  F_0(Z)=H_1^{-1}\E_U X(P,\widehat R_{u_0}),\qquad
  G_0(Z)=\E_V C(D,Z,b,V)^*C(D,Z,b,V).
\end{equation}
Here $X(P,\widehat R_{u_0})$ is the test of Lemma~\ref{lem:dual};
the mean in $F_0$ integrates the selected segment and child. So
$F_0$ is measurable through $q_j$.

The indices needed to define $F_0$ are $u_0,q_j,e_j$, the actual
earlier Alice markers, the auxiliary lists, and the marker pools
at ranks $j$ and later. In $P$ the earlier markers have been fixed
and earlier children averaged out. In each empirical summand all
markers have already been fixed. Thus no earlier pool and no actual
Bob list is needed by $F_0$. In contrast $G_0$ uses just $D$.
This separation is the reason for sampling the auxiliary lists.

\paragraph{Homogeneous gaps.}
Let $P_u$ denote conditional expectation through $u$ on $Z$.
Take the vector functions $F_0\psi,G_0\psi$ in the Hilbert direct
sum with squared norm averaged over $\omega,Z$, whose norms are
at most one. There is a common set of times large enough for the
design and spare points such that
\begin{equation}\label{eq:gap}
          \|(P_v-P_u)(F_0\psi)\|_{L^2}\le\kappa
\end{equation}
whenever $u<v$ belong to the set and lie in one open gap of the
named indices of $F_0$, also in the set. The same holds for $G_0$
with its own indices. Include both directions, all times of the
block, ranks and digits.

Here are the finite details. A test uses at most
$3+m+mr_0+mK$ named indices. For each order type, including
coincidences, and one extra distinct query point $u$, color the
corresponding ordered subset by
$\lfloor\|P_u(F_0\psi)\|_{L^2}^2/\kappa^2\rfloor$ or the analogous
integer for $G_0$. Combine all tests of the same size in a tuple
of colors, using defaults for impossible assignments. Only the
listed times are needed to evaluate a test. The bounds on the
number of sizes and colors depend on $c$ alone, not on the size
of the mixture. Homogenize successively by finite Ramsey, keeping
$4+4m(K+2)$ points. In a fixed gap the query has the same order
type at $u,v$. The difference of the squared projection norms
is at most $\kappa^2$, exactly bounding the squared norm of the
increment by orthogonality.

For completeness, to retain $b$ points homogeneous for $a$-subsets
in $s$ colors, the case $a=1$ is pigeonholing. For $a>1$ select
least remaining points one by one. At selection $i$ thin the tail
so that every newly completed $(a-1)$-tuple has constant color on
adjoining a later point. This costs at most a factor
$s^{\binom{i-1}{a-2}}$ after removing the point. By backward recursion
on the required tail sizes we can select one more point than needed
for the induction on $(a-1)$-subsets. Apply that induction to the
induced colors, using the extra point to complete the last tuple.
This also gives a computable bound for simultaneous homogenization.

\paragraph{Transferring the cutoff.}
Choose a design on the homogeneous set with spare points on both
sides of each pool point. Except with probability at most
$m(r_0+1)/K$, no earlier actual Bob marker coincides with any earlier
Alice or auxiliary marker. On this event enclose each earlier actual
Bob marker between adjacent spare points. Partition $[u_0,q_j]$
into these enclosures and the intervening closed intervals. Each
enclosure avoids the named points of $F_0$; each intervening interval
avoids those of $G_0$. For $f=F_0\psi,g=G_0\psi$,
\[
 \ip{P_v f}{P_v g}_{L^2}-\ip{P_u f}{P_u g}_{L^2}
      =\ip{(P_v-P_u)f}{(P_v-P_u)g}_{L^2}.
\]
Thus the absolute change on each interval is at most $\kappa$
by~\eqref{eq:gap} and the unit bounds. There are at most $2m+2$
intervals. On exceptional lists bound the whole change by two.

At $q_j$ the first factor is already measurable. Averaging over
$D$ and restoring $H_1$ gives the expected test cost against
$R_{q_j}$. At $u_0$ one can project the second factor alone in the
inner product; this gives the same test against $R_{u_0}$. Use
feasibility in~\eqref{eq:dual} at the later endpoint and
\eqref{eq:empirical} at the earlier one. Since $L_t$ is common
at the fixed time, \eqref{eq:slack} yields
\begin{equation}\label{eq:prefix}
       \E L_t^2\Phi(P,R_{q_j})
             \le \E L_t^2\Phi(P,R_{u_0})+c^{-20}.
\end{equation}

\paragraph{One law for every block.}
By~\eqref{eq:initial} and~\eqref{eq:prefix} the mixture's total
payoff at this design is at most
$2(c+1)(400c/\sqrt m+c^{-20})\le c^{-17}$.
For any finite collection of blocks take the convex hull of the
per-design payoff vectors. If it missed the closed lower orthant
at $c^{-17}$, the closest points of the two sets would give a
strictly separating vector. Its coordinates are nonnegative since
the orthant is unbounded downwards. Normalizing their sum to one
gives a contradicting mixture. Thus some design law works for the
collection. The closed payoff constraints on the compact finite
design simplex have the finite intersection property, so one law
works for all blocks. This minimax step requires no compactness
of the set of protocols.
\end{proof}

\section{Coupling the hard inputs and changing depth}\label{sec:coupling}

Let $\mu_0$ give Alice a fair bit and Bob the singleton. Given
$\mu_{d-1}$, apply Lemma~\ref{lem:design} to its marginals and
sample a design by the resulting law. Draw the rank, digits and
common prefix as in the independent experiment. To define $\mu_d$,
change only the coupling of the selected variables in
\eqref{eq:selected}:
\begin{enumerate}
\item Tie the two selected markers to the same uniform point $i$
in the rank-$j$ pool.
\item Use common fair bits strictly between $q_j$ and $i$, opposite
fair bits at $i$, then independent fair bits through $e_j$.
\item Give the selected child pair law $\mu_{d-1}$ independently
of the preceding data.
\end{enumerate}
Keep all other local data independent as before. Each selected
variable retains its entire marginal law. The inputs always continue
at $j$; hence $s_d=(-1)^{f_d}$ equals the selected child's sign.
The construction is finite since the threshold for $n$ was uniform
in child marginals.

Given both root records, inactive children are independent local
samples, independent also of the selected pair. Each local tree
has independent root records at different vertices and independent
leaf data. Even given the entire local tree, any specified word of
$r'$ local child indices is selected with probability at most
$B^{-r'}$. Indeed the opposite digit is uniform given the local root,
and all local children have the same independent marginal regardless
of the chosen index. One can generate the local tree first, then
sample the opposite root given the local root and the opposite
inactive children independently, and repeat on the chosen local
child. The word bound follows by iteration on either side.

\subsection{One short block costs one level}

\begin{lemma}[Replacing a block]\label{lem:block}
At depth $d>0$, condition on design, rank, digits, prefix, tied
marker and both rank-$j$ segments. Keep the selected children $x',y'$
external, and the remaining independent local data coherent. The
output vector of a $c$-transfer block from a unit local start has
the form
\begin{equation}\label{eq:block}
        F_1(x',y')=U_{x'}V_{y'}\chi+E(x',y'),
        \qquad \|\chi\|=1,\qquad \|E\|_{L^2}\le c^{-6}.
\end{equation}
The maps are local isometries. The mean square is over the conditioning
and the actual child pair. At each conditioning $E$ is a product of
local contractions on a shared unit vector with prefactor at most
$2(2^{2c}+1)$.
\end{lemma}
\begin{proof}
In the independent experiment fix design, rank, digits and prefix.
Write $\xi_t$ for the coherent state, and $\xi_t(u,*)$,
$\xi_t(*,v)$, $\xi_t(u,v)$ for the states conditioned on one or
both selected values. By Lemma~\ref{lem:match} there are local
unitaries $U_{u,t},V_{v,t}$ such that
\begin{align*}
 \alpha_t(u)&=\|\xi_t(u,*)-U_{u,t}\xi_t\|,
       &\E_u\alpha_t(u)^2&\le3\Delta^A_t,\\
 \gamma_t(v)&=\|\xi_t(*,v)-V_{v,t}\xi_t\|,
       &\E_v\gamma_t(v)^2&\le3\Delta^B_t .
\end{align*}
Keep spare slots throughout. At time zero both single matches and
the simultaneous match can be exact: the unconditioned and conditioned
local preparations are isometries. Their range identification is a
partial isometry, which on the prepared vectors agrees with its
two-slot unitary dilation.

Write $\delta_t(u,v)=\|\xi_t(u,v)-U_{u,t}V_{v,t}\xi_t\|$.
All four states propagate by the same controlled map on retained
labels. If Alice sends, call this map $D_1$ and suppress the indices
$u,v$. Use $x,a_1,b_1,d_1$ for the full, Alice-conditioned,
Bob-conditioned and doubly conditioned vectors at time $t$, and
$U,V,U',V'$ for old and new matches. With $V$ extended by identity
on the incoming qubit,
\begin{align*}
 D_1d_1-U'V'D_1x
    ={}&D_1(d_1-UVx)+D_1V(Ux-a_1)+V(D_1a_1-U'D_1x)\\
       &+U'D_1(Vx-b_1)+U'(D_1b_1-V'D_1x).
\end{align*}
Only $D_1V=VD_1$ in the wire identification and $VU'=U'V$ are used.
The reversed send gives the same bound, namely
\[
       \delta_{t+1}\le\delta_t+\alpha_t+\alpha_{t+1}
                                      +\gamma_t+\gamma_{t+1}.
\]
Each added term uses a single marginal. Thus we can take root mean
squares under the \emph{coupled} law. By the triangle inequality,
Cauchy--Schwarz and~\eqref{eq:design},
\[
                   \|\delta_c\|_{L^2}
                    \le 2\sqrt{6(c+1)c^{-17}}\le c^{-6}.
\]
Fixing the root portions of $u,v$ gives exactly the desired actual
block vector $\xi_c(u,v)$. Take $\chi=\xi_c$ and use the matching
unitaries with those root portions fixed. The difference has the
stated prefactor by~\eqref{eq:productform} and~\eqref{eq:sumrule}.
\end{proof}

\subsection{An arbitrary product through many levels}

For a vector function
\begin{equation}\label{eq:pref}
             F_0(x,y)=M_0 A(x)C(y)\psi,\qquad\|\psi\|=1,
\end{equation}
with local contractions, condition on the root pairs along the
selected path for $r'$ levels. Denote that conditioning by
$\lambda_{r'}$. Put independent inactive data into orthogonal
local labels with square-root probability amplitudes. The resulting
lift $F_{r'}$ on the remaining pair of law $\mu_{d-r'}$ still has
form~\eqref{eq:pref} with unchanged $M_0$, by stacking weighted
columns. This lift preserves mean squared norm and composes up to
register order. Below we use $r$ for the number of lifted levels
when the gadget length is not in play.

\begin{lemma}[Deep approximation]\label{lem:deep}
Let $\beta=B^{1/4}=c^2$. For $1\le r\le d$ there are local
isometries, allowed to depend on the conditioned roots, such that
\begin{equation}\label{eq:deep}
             G_r=U_{x'}V_{y'}\chi_{\lambda_r},\qquad
             \|F_r-G_r\|_{L^2}\le4M_0\beta^{-r}.
\end{equation}
\end{lemma}
\begin{proof}
In the Alice marginal let $P=A^*A$. For each word $w$ of length
$r$ consider the root records strictly above $w$ along its path.
Let $D_w$ be the conditional mean of $P$ given these records and
the subtree at $w$, minus the mean given only the records.
The differences $D_w\psi$ are mutually orthogonal in mean square.
For two distinct words, condition through the divergence vertex:
the remaining branches are independent and the differences are
centered. Each difference is a nested orthogonal projection
difference of $P\psi$, so pairing their sum with $P\psi$ gives
\begin{equation}\label{eq:projection}
                      \sum_{|w|=r}\E\|D_w\psi\|^2\le1.
\end{equation}
The conditional word bound now bounds the mean square for the
selected word by $B^{-r}$. The same holds on Bob's side.

At fixed $\lambda_r$ the Gram of the lifted column $A_r(x')$ is
the first conditional mean, since the inactive data retain their
marginal laws. Denote the second by $P_0$. Against a Bob contraction
$S$, the functional difference of $A_r(x')\psi$ and
$\sqrt{P_0}\psi$ is $\ip{D_w\psi}{S\psi}$. Consequently
Lemma~\ref{lem:match}, with clean slot embeddings as needed,
allows replacement by $U_{x'}\sqrt{P_0}\psi$ at mean squared
cost at most $3B^{-r/2}$. Repeat on Bob's side with $R_0$.
In the first comparison keep the actual Bob contraction; in the
second keep the approximating Alice contraction. Commutation
ensures that each error is bounded by its one-side estimate.
Take $\chi_{\lambda_r}=M_0\sqrt{P_0}\sqrt{R_0}\psi$ and sum
root-mean-square errors, using $2\sqrt3<4$.
\end{proof}

\section{The depth induction and single-copy cost}\label{sec:induct}

The error in Lemma~\ref{lem:block} is small for one block, but
the depth need not be small compared with its reciprocal. We
charge an error according to both its actual norm and the prefactor
in its product representation. Linearity lets us telescope between
successive approximations rather than summing an error per level.

For a continuation $\UU_{x,y}$ of local isometries and at most $b$
blocks of at most $c$ transfers each, use the signed amplitude
\begin{equation}\label{eq:amp}
   \LL_{d,b}(F_0)=\E_{\mu_d}s_d(x,y)
            \ip{A_*(x)C_*(y)\omega}{\UU_{x,y}F_0(x,y)}.
\end{equation}
The test is a product of local contractions on a unit vector $\omega$.
An independent finite outer parameter may choose the specification,
including spaces, start, test and continuation. We then include that
parameter in all averages. Always $|\LL_{d,b}(F_0)|\le\|F_0\|_{L^2}$.

\paragraph{Conditioning convention.}
Lift the test along with the start: give both sides of the inner
product the same inactive labels and square-root weights, and control
the continuation by these labels and the remaining external inputs.
Orthogonality recovers the exact probabilities, and the sign is the
child sign. At a block replacement the test also carries the full
input labels used in the coherent preparation. The current external
input is available separately to control the continuation even if an
approximation changes a label. Thus for each external pair the same
linear isometry acts on both terms of any subtraction. Extend by
identities on spare registers. Conditioned roots become outer
parameters independent of the next active pair. In this convention
successive lifts preserve~\eqref{eq:amp} with a consistent test and
continuation at each depth.

\begin{lemma}[No transfers]\label{lem:zero}
For scalar functions $a,b'$,
\begin{equation}\label{eq:zero}
  |\E_{\mu_d}s_d\,a(x)b'(y)|\le B^{-d/2}\|a\|_{L^2}\|b'\|_{L^2}.
\end{equation}
The same bound holds for inner products of vector functions.
\end{lemma}
\begin{proof}
The sign has mean zero given Bob's input. This holds for the fair
bit and follows inductively by first conditioning on both roots
and Bob's array. At depth zero the estimate is Cauchy--Schwarz.
Otherwise fix the roots and average over inactive children. From
Alice's projection to the selected coordinate subtract her mean
over the entire array at that root, using the zero conditional
sign mean. For a given Alice root, the centered one-coordinate
projections have sum of squared norms at most the squared norm of
her function, by independence. Each index is selected with conditional
probability at most $1/B$. Thus after averaging the roots the mean
square of the selected centered projection is at most
$\|a\|_{L^2}^2/B$. On Bob's side each uncentered projection is
contractive at his root. Apply the child estimate and Cauchy--Schwarz
over roots to obtain~\eqref{eq:zero}. Expand in an orthonormal basis
and use Cauchy--Schwarz over components for the vector version.
\end{proof}

\begin{lemma}[Weighted induction]\label{lem:tel}
Put $z_0=1+1/c$ and $g_0=1+2/c$.
\begin{enumerate}
\item For $F_0=U_xV_y\chi$ with local isometries and
$\|\chi\|_{L^2}\le a_0$,
\begin{equation}\label{eq:clean}
                  |\LL_{d,b}(F_0)|\le a_0 g_0^b z_0^{-d}.
\end{equation}
\item For~\eqref{eq:pref} with $\|M_0\|_{L^2}\le M'$ and
$\|F_0\|_{L^2}\le a_0$, where $0<a_0\le M'$, let
$k=1+\ceil{\log_\beta(M'/a_0)}$. Then
\begin{equation}\label{eq:dirty}
                  |\LL_{d,b}(F_0)|\le 2a_0 z_0^k g_0^b z_0^{-d}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
At each block count prove~\eqref{eq:clean} for all depths, then
\eqref{eq:dirty} by depth induction. For $b=0$ absorb terminal
local maps into the products. With a normalized local start the
unsigned inner product has form
$\ip{M_x^*\omega}{N_y\chi}$ with contractions, by regrouping local
maps. For rectangular slots the two vectors use Alice's registers
of $\chi$ and Bob's of $\omega$. Lemma~\ref{lem:zero} and
$z_0\le\sqrt B$ imply~\eqref{eq:clean} by scaling and averaging.

\paragraph{From local starts to general products.}
Assume~\eqref{eq:clean} at the current count. If $d\le k$ use
the norm bound. Otherwise take the approximants of
Lemma~\ref{lem:deep} for $k\le r<d$, and set $G_d=F_d$.
For $r=k+j<d$, since $\beta^{k-1}\ge M'/a_0$,
\[
 \|F_r-G_r\|_{L^2}\le4a_0\beta^{-j-1},\qquad
 \|G_r\|_{L^2}\le a_0(1+4\beta^{-j-1}).
\]
By linearity and the conditioning convention, the amplitude is the
sum of the contribution of $G_k$ and the contributions of
\[
        G_{r+1}-\lift_{r\to r+1}G_r,\qquad k\le r<d.
\]
The first costs at most $a_0(1+4/\beta)g_0^b z_0^{-d+k}$
by~\eqref{eq:clean}. Inserting the exact lift shows that the
difference at $k+j$ has root-mean-square norm at most
$a_j'=8a_0\beta^{-j-1}$. Except at the last difference, its product
prefactor has root-mean-square norm at most $6a_0$: a lift of a local
isometry is isometric by orthogonal labels, and~\eqref{eq:sumrule}
gives $4a_0(1+4/\beta)\le6a_0$.

Apply~\eqref{eq:dirty} inductively at depth $d-r-1$ with budgets
$6a_0,a_j'$. The new index is
$1+\ceil{\log_\beta(3\beta^{j+1}/4)}\le j+3$.
The last difference at depth zero satisfies the same estimate by
its actual norm alone. Dividing the sum by $a_0g_0^b z_0^{-d+k}$
gives at most
\[
    1+\frac4\beta+\sum_{j\ge0}16\beta^{-j-1}z_0^{2j+4}
      =1+\frac4\beta+\frac{16z_0^4}{\beta-z_0^2}\le2,
\]
since $\beta\ge2^{20}$ and $z_0\le2$. This proves~\eqref{eq:dirty}.

\paragraph{Removing the first block.}
To prove~\eqref{eq:clean} for $b>0$, use both estimates at $b-1$.
Normalize the starting vector at each outer parameter and average
after rescaling; zero starts contribute zero. Depth zero is immediate.
At positive depth pad the first block if needed and apply
Lemma~\ref{lem:block}. The local term costs at most
$g_0^{b-1}z_0^{-(d-1)}$. For the error use~\eqref{eq:dirty} with
$M'=2(2^{2c}+1)$ and $a_0=c^{-6}$. Since
\[
           M'c^6\le 2^{2c+2}c^6\le(c^2)^{c-1}
\]
by $2c+2\le(2c-8)\log c$, we have $k\le c$ and
$z_0^k\le z_0^c\le\sum_{i\ge0}1/i!\le3$. The sum costs at most
\[
        g_0^{b-1}z_0^{-d}\,z_0(1+6c^{-6})\le g_0^b z_0^{-d}
\]
because $6(c+1)\le c^6$. This closes both inductions.
\end{proof}

\begin{proof}[Proof of the single-copy bound in Theorem~\ref{th:main}]
For a two-party commuting protocol with $q$ transfers apply the
output sign and reverse all operations and transfers. Its amplitude
against the initial vector is the expected answer sign on each
input. Error at most $1/3$ implies correlation at least $1/3$ with
$s_T$ under $\mu_T$. The doubled circuit fits~\eqref{eq:amp} with
unit local start and constant test. For $q<cT/16$ it uses at most
\[
             b=\ceil{2q/c}\le T/8+1\le T/4
\]
blocks. By~\eqref{eq:clean} and $g_0\le z_0^2$, the correlation
is at most $z_0^{-T/2}\le1/4$, since $z_0^c\ge2$ and $T\ge4c$.
This is impossible.

Take $q_*$ to be the largest integer strictly below $cT/16$.
By Theorem~\ref{th:lift}, success with at most $q_*$ individual
transfers at unbounded gadget lengths would give just such a
two-party protocol. Thus all sufficiently large finite lengths
work. Expanding broadcasts costs at most a factor $p-1$, proving
\eqref{eq:one} in the commuting model and hence in both spatial
models. This completes Theorem~\ref{th:main}.
\end{proof}

\section{A terminating specification of the table}\label{sec:finite}

The proof permits a finite choice of all parameters without a bound
on prior entanglement. We spell out how to obtain one table; the
search is not intended as an efficient algorithm.

\paragraph{Tree parameters.}
Given any rational $0<\alpha'<\alpha$, take the first power of two
$c\ge1024$ with $16(p-1)(280\log c+p)/c<\alpha'$. For
\eqref{eq:slack} use $D_*=4\Lambda^2c^{20}$ and
\begin{align*}
 H_0&=2D_*,\qquad H_1=H_0+1,\qquad r_0=(2H_1D_*)^2,\\
 K&=2H_1m(r_0+1)D_*,\qquad
 \kappa=(H_1(2m+2)D_*)^{-1}.
\end{align*}
Each term in parentheses in~\eqref{eq:slack} is $1/D_*$.
For each possible subset size enumerate all assignments of the
formal time slots of a test and its query onto an ordered set of
that size, including both sides, both functions, digits, ranks and
block times. With $a$ such assignments, $(1+\kappa^{-2})^a$
bounds the joint color count. Apply the finite recursion of
Lemma~\ref{lem:design} backwards over these sizes starting with
$4+4m(K+2)$ retained points. Choose $n$ at least the resulting
bound and at least $2^{4c}$. The design law is used only in the
proof, not to evaluate the function. Choose the least permissible
$\ell$ and fill out the decoder of Section~\ref{sec:embedding}
in lexicographic order, assigning unused codes to the first tree.

\subsection{Dyadic exclusion of short circuits}

We use a word-moment formulation in the spirit of the
Navascu\'es--Pironio--Ac\'in hierarchy~\cite{NPA}. For a given $r$
list every prescribed schedule of at most $q_*=\ceil{cT/16}-1$
individual transfers and every designated output. There are finitely
many. Use one clean slot per transfer as in Theorem~\ref{th:lift}.
Between transfers combine local processing at each player into one
unitary matrix on owned wire slots, allowing identities. Store received
messages before measuring a private output sign. Include symbols for
every matrix entry at every possible view and for every final sign
of the reporting player. Private storage is absorbed in the local
algebras. Require both unitary matrix identities, self-adjointness
and squaring to the identity for signs, and commutation of all
different players' symbols and adjoints at all views.

For each word $w$ in symbols and adjoints introduce a complex moment
$m_w$ with real and imaginary parts in $[-1,1]$. Extend $m$ linearly
to polynomials. Enumerate the following tests with rational coefficients:
\begin{enumerate}
\item Set $m_1=1$ for the empty word and $m_{w^*}=\overline{m_w}$.
For every defining operator relation $P=0$ impose $m_{uPv}=0$
in every pair of word contexts $u,v$.
\item For each finite $\QQ(i)$-linear combination $a$ of words
and each letter $S$ including adjoints, require
\[
             m_{a^*a}\ge0,\qquad m_{a^*a-a^*S^*Sa}\ge0 ,
\]
including reality of both quantities.
\item At each input expand the circuit, output sign and adjoint
circuit in the prescribed wire bases. The expected sign is a finite
linear expression in the moments. Require it to be real and, after
multiplication by $(-1)^F$, at least $1/3$.
\end{enumerate}
An actual strategy supplies these moments. Conversely a solution
gives a commuting strategy by the word-space construction of
Theorem~\ref{th:lift}. Rational complex coefficients suffice by
continuity on each finite span. The context equations impose the
relations on the entire dense span, not only on the starting vector.
All-views commutation makes the grouping argument of that theorem
applicable to the resulting strategies.

\paragraph{Search and termination.}
At stage $s$ try $1\le r\le s$. For each schedule take the first
$s$ tests of a fixed exhaustive enumeration, and subdivide the
appearing real coordinates into closed dyadic intervals of length
$2^{-s}$. Reject a box if rational interval evaluation excludes a
required equality or makes a required inequality impossible. Stop
at the first stage with a length for which every schedule and output
has every box rejected, choosing the least such length at that stage.

A genuine solution survives in some box. Conversely, for a fixed
schedule with surviving boxes at unbounded stages, extend their
centers by zeros on unused coordinates and take a coordinatewise
convergent diagonal subsequence. Each fixed test eventually appears
and its evaluation width tends to zero. The limiting moments satisfy
all the tests. Thus each impossible schedule is eventually rejected
at every subsequent stage. By~\eqref{eq:one} in its individual-transfer
form, for some finite $r$ all the finitely many schedules are
impossible. The search therefore terminates. The argument specifies
a table for this family without a general decision procedure for
commuting strategies.

\section{Limits of termwise tests}\label{sec:limits}

Proposition~\ref{prop:product} estimated one cylinder product at a
time after expanding a circuit. We now show why that method cannot
recover~\eqref{eq:one}. A \emph{single product} below is the expectation
in a fixed shared state of a product of local contractions, each
depending only on its player's view. For real signed weights $w$
write $D_w$ for the supremum of the absolute pairing with one such
product, and $\langle w,S\rangle=\sum_x w(x)S(x)$.

\subsection{An exact product for the scaled sign}

For the exact two-party tree protocol let Alice's vector have one
at every compatible terminal transcript and zero elsewhere. Give
Bob the analogous vector with the public answer sign on compatible
transcripts. Each transcript prescribes separate constraints on the
local inputs because at each step the relevant input and common
prefix determine the message. Exactly one transcript is mutually
compatible. Thus these vectors have inner product $(-1)^{f_T}$ and
squared norms at most $M$ from~\eqref{eq:M}.

For any two real vectors of norm at most one, their inner product
can be realized by a single entangled product, as in the Clifford
representation of quantum correlations~\cite{Tsi}. For dimension $d$
put
\[
 \Gamma_j=Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(d-j)},
 \qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \quad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
These matrices square to $I$, anticommute in pairs and are orthonormal
for normalized trace. Hence $\Gamma(u)=\sum_j u_j\Gamma_j$ is a
contraction for $\|u\|\le1$. On a maximally entangled pair of dimension
$2^d$, the expectation of $\Gamma(u)\otimes\Gamma(v)^{\mathsf T}$
is $2^{-d}\Tr(\Gamma(u)\Gamma(v))=u\cdot v$ by direct expansion.

Divide each transcript vector by $\sqrt M$ and use the two players
of Section~\ref{sec:batch}, with identities elsewhere. Thus
$S_F/M$ for $S_F=(-1)^F$ is itself a single product, and
\begin{equation}\label{eq:ceiling}
                   |\langle w,S_F\rangle|\le M D_w .
\end{equation}
In particular a proof that only bounds each of the $4^t$ terms
by $D_w$ cannot force more than $O(\log M)$ transfers through this
comparison, even with signed weights. The larger bound uses the
order in which states evolve.

\subsection{The promise selector and the open inverse}\label{sec:selector}

The classical NOF construction~\cite{ChenN} also suggests asking
for an exponential separation in the amortized parameter. We give
the exact conditional implication, since it isolates a different
lifting problem.

At depth one let $E$ be the promise that the first difference
exists at a common marked rank. Write $k=\log c$. Restricting the
compatible transcript pools to continuing runs leaves at most
$2mB$ choices per local input. The protocol of Section~\ref{sec:batch}
on $E$ therefore uses $O(Nk)+o(N)$ bits at fixed tree parameters.

\begin{proposition}[Depth-one promise]\label{prop:promise}
Every two-party commuting protocol correct on $E$ at error at most
$3/8$ uses at least $c$ individual transfers.
\end{proposition}
\begin{proof}
If it used at most $c-1$, send any Alice answer to Bob in one more
transfer and pad to $c$ before Bob's final measurement. Store the
answer as a bit, or control the measurement by Bob's retained
labels. Under $\mu_1$ all inputs lie in $E$. In~\eqref{eq:block}
the active Alice child is a fair bit and Bob's child a singleton.
Given the conditioning of that lemma, the matched vector depends
on this bit only by an Alice unitary. Hence its Bob sign expectation
has zero correlation with the target sign. Replacing it by the
true vector changes the mean correlation by at most $2c^{-6}$
by Cauchy--Schwarz and the two unit norms. Correctness requires at
least $1/4$, a contradiction.
\end{proof}

Put arrays of the two local inputs on two foreheads, and one
selector coordinate on each of the other $p-2$ foreheads. The tuple
of coordinates addresses a cell. Return zero unless \emph{every}
cell lies in $E$, and otherwise give the selected answer. A helper
who sees both arrays can post the global validity bit. Substitute
a fixed valid pair on rejected coordinates and use the promised
protocol at the selected cell. This gives $O_p(Nk)+o(N)$ bits on
the resulting total table.

For selector sizes at least $B$, the matching GIP restriction uses
the same Alice input for her $\log B$ source bits in every cell.
At cell $(i_1,\ldots,i_{p-2})$ take Bob's digit word to be his
source string multiplied entrywise by the $\log B$-bit decodings
of $i_1,\ldots,i_{p-2}$, using surjections. In the depth-one
restriction of Section~\ref{sec:embedding} all cells continue, so this
embeds $\GIP_{p,\log B}$. Proposition~\ref{prop:product} gives the
matching $\Theta_p(Nk)$ rate for large $N$.

\begin{corollary}[Conditional exponential separation]\label{cor:conditional}
Suppose for each sufficiently large $k$ some finite selector sizes
at least $B$ admit the following inverse: a $q$-transfer commuting
NOF protocol of error $1/3$ on all-valid arrays yields a two-party
commuting protocol defined at all views, accurate to $3/8$ on $E$,
using at most $C_p(q+1)$ transfers for a constant independent of $k$.
Then the total selector tables have one-copy cost $\Omega_p(2^k)$
and whole-vector cost $\Theta_p(Nk)$ for sufficiently large $N$.
\end{corollary}
\begin{proof}
Restrict a total protocol to all-valid arrays, apply the proposed
inverse and use Proposition~\ref{prop:promise}. The vector estimates
were just proved.
\end{proof}

The inverse is open here. A helper sees both arrays and can test
validity in every cell. Conditioning on a selected pair does not
give the missing-argument structure of~\eqref{eq:cylinder} for that
helper. Nor can its alternative quantum responses simply be recorded
in a classical table. In the two-setting test of~\cite{CHSH}, signs
$a_0,a_1,b_0,b_1$ obey
$|a_0(b_0+b_1)+a_1(b_0-b_1)|=2$, whereas $Z,X$ and
$(Z+X)/\sqrt2,(Z-X)/\sqrt2$ on a maximally entangled pair give
$2\sqrt2$ by the trace formula. A random classical response table
would still obey the bound two.

\subsection{The prediction-kernel Gram ceiling}

The following statement applies even when a promise destroys the
exact rectangle count. Consider a finite exact two-party protocol
on a finite promise with a public terminal answer and finite public
randomness. At a node the sender uses a next-symbol probability
kernel and the receiver has a prediction distribution, each
depending only on its local input, public seed and history. Complete
unreachable histories by defaults. For a realized symbol with
sender probability $p_j$ and prediction $q_j$ define the positive
prediction cost to be $[\log(p_j/q_j)]_+=\max(0,\log(p_j/q_j))$.

\begin{theorem}[Prediction kernel]\label{th:kernel}
Suppose that on every valid pair the expected sum of positive
prediction costs is at most $K_0<\infty$. For $0<\eta<1$ there
are real unit-ball vectors $a(x),b(y)$ with
\[
          \left|(-1)^{f(x,y)}
                 -2^{K_0/(2\eta)}\ip{a(x)}{b(y)}\right|\le\eta
\]
on the promise.
\end{theorem}
\begin{proof}
Fix the public seed. For each terminal transcript let $P_x,P_y$
be the two products of outgoing probabilities and $Q_x,Q_y$ the
corresponding products of predictions of incoming symbols. Empty
products are one. Each of $a_x=P_xQ_x$ and $b_y=P_yQ_y$ is a
normalized law on transcripts by the tree rule. Give zero-mass
components the zero vector. For positive components put
\[
       u_x=\tfrac12\log(P_x/Q_x),\qquad
       v_y=\tfrac12\log(P_y/Q_y),\qquad S=K_0/(2\eta).
\]
On a valid pair every transcript of positive true probability has
positive predictions almost surely, since the expected cost is
finite. Its mass is
\[
          P_xP_y=\sqrt{a_xb_y}\,2^{u_x+v_y}.
\]
Replace the exponential by $2^S2^{-|u_x-(S-v_y)|}$. This is exact
for $u_x+v_y\le S$ and only decreases mass otherwise. The signed
total log ratio is $2(u_x+v_y)$, at most the positive cost. By
Markov's inequality the discarded mass, averaging over the seed
as well, is at most $\eta$. For $K_0=0$ there is no loss.

For any finite set of real arguments, $2^{-|s-t|}$ is a Gram
kernel of real unit vectors. Sort the distinct arguments and start
with a unit vector. At each successive gap $\delta$ multiply the
preceding vector by $2^{-\delta}$ and add a fresh orthogonal vector
of length $\sqrt{1-2^{-2\delta}}$. Pairwise correlations telescope.
In each transcript slot use the vectors for $u_x$ and $S-v_y$,
weighted by $\sqrt{a_x}$ and $\sqrt{b_y}$, attaching the public
terminal sign to one side. Take direct sums over transcripts and
over seeds with square-root seed weights. The two norms are at most
one; exactness of the protocol and the discarded-mass bound prove
the claim.
\end{proof}

For the total selector apply the Clifford representation at the
selected cell. A helper multiplies by the global validity indicator,
and one more helper-only term supplies the constant sign on invalid
arrays. The total sign is approximated within $\eta$ by a combination
of single products of absolute coefficient sum at most
$1+2^{K_0/(2\eta)}$. In particular, at $\eta=1/3$,
\[
    |\langle w,S_F\rangle|-\tfrac13\|w\|_1
                       \le (1+2^{3K_0/2})D_w .
\]
This limits termwise signed-witness arguments to $O(K_0+1)$ at
constant error. For the marked promise, uniform compatible transcript
predictions give $K_0\le2\log(2mB)$. The ceiling concerns this
relaxation, whereas Proposition~\ref{prop:promise} uses the
chronological structure of a short block.

\section{Reproducing the finite checks}\label{sec:checks}

Run \texttt{python -B verify\_certificates.py} with the Python
standard library. The verifier uses integers, rational numbers
and pairs of rationals for $\QQ(i)$. It checks finite identities
and small instances of the constructions:
\begin{itemize}
\item The depth-one table with $n=3$ and $m=B=2$ is evaluated on
all $36\,864$ pairs, including rejections. The $210$ terminal classes
give the signed transcript factorization. A depth-three binary
restriction tests $37\,376$ GIP inputs for three through five players.
\item The cylinder checks cover all $4\,096$ three-player sign-mask
triples on one column, four operator words with fiber inversion and
$225$ mixed Gram comparisons. Complex matrix tests distinguish
compression to the common cyclic space from gluing the complements.
They cover $64$ wire blocks and $347$ gluing and moment tests.
\item A noncommuting reveal tree tests~\eqref{eq:res} and its
derivative estimates on $126$ transitions. There are $149$ additional
local matching and dual tests, as well as checks of marker coupling,
tree projections, prefix transfer and the induction constants.
\item The transcript predictions are checked on $1\,024$ prefix
products, and the Gram clipping identity on $5\,184$ cases.
Further checks cover Clifford relations, binomial tails and
dyadic moment constraints.
\end{itemize}
These finite calculations illustrate the proofs. The all-depth
induction, the limiting representation and termination in
Section~\ref{sec:finite} are analytic arguments; the table search
at theorem parameters is not part of the executable.

\end{document}